\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Leftist Heaps and Verified Heapsort in Lean~4: Null-Path-Length Bounds, Logarithmic Merge Complexity, and Multiset-Preserving Sorting}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{LeftistHeaps.lean}, namespace \texttt{LeftistHeaps}, 1{,}607 lines, 56{,}400 bytes) of leftist min-heaps, their exact exponential null-path-length size lower bound, logarithmic merge-step complexity, and verified heapsort. Built solely over Lean's core library with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms, the development covers: (i)~a computable boolean total-order interface (\texttt{TotalOrder}) with derived decidable equality, extensional list-multiplicity equality (\texttt{SameElems}) proved equivalent to \texttt{List.Perm}, adjacent-vs.-pairwise sortedness equivalence, and uniqueness of sorted permutations; (ii)~the leftist heap representation (\texttt{LHeap}) with cached rank, right-spine length (\texttt{npl}), and true minimum leaf distance (\texttt{trueNPL}), proving their exact three-way coincidence under the leftist invariant together with equivalence between local and global min-heap order; (iii)~the universal exponential lower bound $2^{\mathrm{trueNPL}(h)} \le \mathrm{size}(h) + 1$, its rank and right-spine corollaries, the logarithmic upper bound $\mathrm{rank}(h) \le \lfloor \log_2(\mathrm{size}(h) + 1) \rfloor$, and an explicit family of complete trees witnessing exact sharpness for every rank $k \in \mathbb{N}$; (iv)~verified implementations of \texttt{merge}, \texttt{insert}, \texttt{findMin}, \texttt{deleteMin}, top-down \texttt{fromList}, and bottom-up pairwise \texttt{fromListFast}, preserving validity, size, and exact element multiplicities while satisfying the explicit merge-step bound $\mathrm{mergeSteps}(h_1, h_2) \le \mathrm{npl}(h_1) + \mathrm{npl}(h_2) + 1$ and its logarithmic corollaries; (v)~verified top-down and bottom-up heapsort algorithms proving sortedness, exact count preservation, \texttt{List.Perm}, mutual equality, fixed-point behavior on sorted inputs, and idempotence; and (vi)~concrete kernel-checked examples over $\mathbb{N}$ and $\mathbb{Z}$, a rank-$3$ sharpness witness, and an invariant-independence counterexample. All 28 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (24 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Quot.sound}; 1 using \texttt{propext}; and 2 using no axioms at all).
\end{abstract}

\noindent\textbf{MSC2020:} 68P05, 68P10.\\
\textbf{Keywords:} leftist heaps, priority queues, null path length, heapsort, formal verification, Lean~4.

\section{Introduction}
Leftist heaps, introduced by Crane~\cite{crane1972} and analyzed in Knuth's \emph{The Art of Computer Programming}~\cite{knuth1998}, are a classic purely functional mergeable priority queue. By biasing every subtree so that its left child has null path length (NPL) at least that of its right child, a leftist heap forces every right spine to have length at most $\lfloor \log_2(n + 1) \rfloor$, turning merging---and hence insertion and minimum deletion---into worst-case $O(\log n)$ purely recursive operations. As emphasized by Okasaki~\cite{okasaki1998}, their simple structural invariants also make leftist heaps an ideal vehicle for both top-down and bottom-up priority-queue construction and for heapsort~\cite{williams1964}.

This paper documents a single-file, zero-import Lean~4.37.1~\cite{moura2021} formalization (\texttt{LeftistHeaps.lean}, namespace \texttt{LeftistHeaps}). Every operation is completely computable over an arbitrary boolean total order, every structural and functional invariant is proved directly in Lean's core library without Mathlib, and every concrete example is verified by kernel reduction and equational rewriting without \texttt{native\_decide}. The full Lean transcript and \texttt{\#print axioms} audit of 28 declarations are recorded in \texttt{anc/verification.log}.

\section{Total Orders, Multiset Equality, and Sorted Lists}
\label{sec:orders}

To keep all heap operations and sorting functions computable without requiring separate \texttt{DecidableEq} or \texttt{DecidableLE} typeclasses, we parameterize the development by a class \texttt{TotalOrder} on a type~$\alpha$ providing a boolean predicate $\mathrm{le} : \alpha \to \alpha \to \mathrm{Bool}$ satisfying reflexivity (\texttt{le\_refl}), transitivity (\texttt{le\_trans}), totality (\texttt{le\_total}), and antisymmetry (\texttt{le\_antisymm}). We derive a computable equality test
\[
\mathrm{eqb}(a, b) := \mathrm{le}(a, b) \mathbin{\&\&} \mathrm{le}(b, a)
\]
and prove $\mathrm{eqb}(a, b) = \mathrm{true} \iff a = b$ (\texttt{eqb\_eq\_true\_iff}) and $\mathrm{eqb}(a, b) = \mathrm{false} \iff a \ne b$ (\texttt{eqb\_eq\_false\_iff}). We instantiate \texttt{TotalOrder} for both $\mathbb{N}$ (via \texttt{Nat.ble}) and $\mathbb{Z}$ (via \texttt{decide (a <= b)}).

We also define a fueled, computable floor base-2 logarithm $\mathrm{floorLog2}(n) := \mathrm{floorLog2Aux}\,n\,n$ and prove its Galois-like characterization:
\begin{itemize}
\item \texttt{le\_floorLog2\_of\_pow2\_le}: $2^k \le n \implies k \le \mathrm{floorLog2}(n)$,
\item \texttt{pow2\_floorLog2\_le}: $1 \le n \implies 2^{\mathrm{floorLog2}(n)} \le n$,
\item \texttt{floorLog2\_pow2}: $\mathrm{floorLog2}(2^k) = k$,
\item \texttt{floorLog2\_mono}: $1 \le m \le n \implies \mathrm{floorLog2}(m) \le \mathrm{floorLog2}(n)$.
\end{itemize}

Using \texttt{TotalOrder.eqb}, we define list multiplicity \texttt{listCount x xs} and extensional multiset equality $\mathrm{SameElems}(xs, ys) := \forall x,\; \mathrm{listCount}\,x\,xs = \mathrm{listCount}\,x\,ys$. An auxiliary first-occurrence deletion function \texttt{eraseOne} establishes the exact bridge to Lean's inductive permutation relation:

\begin{theorem}[\texttt{sameElems\_iff\_perm}]
For any two lists $xs, ys : \mathrm{List}\,\alpha$ over a \texttt{TotalOrder}~$\alpha$,
\[
\mathrm{SameElems}(xs, ys) \iff \mathrm{List.Perm}\,xs\,ys.
\]
\end{theorem}

Sortedness is defined both adjacently (\texttt{IsSorted}) and universally (\texttt{IsPairwiseLe}: each head is $\le$ every element in its tail). We prove their equivalence (\texttt{isSorted\_iff\_isPairwiseLe}) and establish canonical uniqueness of sorted permutations:

\begin{theorem}[\texttt{eq\_of\_isSorted\_sameElems}]
If $\mathrm{IsSorted}(xs)$, $\mathrm{IsSorted}(ys)$, and $\mathrm{SameElems}(xs, ys)$, then $xs = ys$.
\end{theorem}
\begin{proof}
By structural induction on the lists. The empty/non-empty cases are ruled out by evaluating \texttt{listCount} at the non-empty head. For $x :: xs$ and $y :: ys$, membership transfer via \texttt{SameElems.mem\_iff} and \texttt{head\_le\_of\_isSorted} yields both $\mathrm{le}(x, y)$ and $\mathrm{le}(y, x)$, so $x = y$ by antisymmetry. Canceling the head multiplicity gives $\mathrm{SameElems}(xs, ys)$, and the inductive hypothesis concludes $xs = ys$.
\end{proof}

\section{Leftist Heap Representation and Invariants}
\label{sec:invariants}

\begin{definition}[Leftist Heap]
The inductive type \texttt{LHeap}~$\alpha$ has two constructors:
\[
\mathrm{empty} : \mathrm{LHeap}\,\alpha, \qquad
\mathrm{node} : \mathbb{N} \to \alpha \to \mathrm{LHeap}\,\alpha \to \mathrm{LHeap}\,\alpha \to \mathrm{LHeap}\,\alpha,
\]
where the $\mathbb{N}$ field caches the node's rank.
\end{definition}

We define three distinct rank measures on any binary tree $h : \mathrm{LHeap}\,\alpha$:
\begin{itemize}
\item $\mathrm{storedRank}(h)$: the cached $\mathbb{N}$ field at the root ($0$ for \texttt{empty});
\item $\mathrm{npl}(h)$: the right-spine length ($\mathrm{npl}(\mathrm{empty}) = 0$, $\mathrm{npl}(\mathrm{node}\;\_\;\_\;\_\;r) = \mathrm{npl}(r) + 1$);
\item $\mathrm{trueNPL}(h)$: the true shortest root-to-empty path length ($\mathrm{trueNPL}(\mathrm{empty}) = 0$, $\mathrm{trueNPL}(\mathrm{node}\;\_\;\_\;l\;r) = \min(\mathrm{trueNPL}(l), \mathrm{trueNPL}(r)) + 1$).
\end{itemize}
We also define $\mathrm{size}(h)$, $\mathrm{height}(h)$, $\mathrm{All}(P, h)$, $\mathrm{Mem}(x, h)$, preorder traversal $\mathrm{toList}(h)$, and exact key multiplicity $\mathrm{count}(x, h)$, proving $\mathrm{listCount}\,x\,(\mathrm{toList}\,h) = \mathrm{count}\,x\,h$ (\texttt{listCount\_toList}) and $\mathrm{Mem}\,x\,h \iff 0 < \mathrm{count}\,x\,h$ (\texttt{mem\_iff\_count\_pos}). On arbitrary trees we have the chain $\mathrm{trueNPL}(h) \le \mathrm{npl}(h) \le \mathrm{height}(h)$ and $\mathrm{npl}(h) \le \mathrm{size}(h)$.

\begin{definition}[Heap Order and Leftist Invariants]
\begin{enumerate}
\item \emph{Global min-heap order} (\texttt{IsMinHeap}): every node key~$a$ satisfies $\mathrm{All}(\lambda x.\;\mathrm{le}\,a\,x = \mathrm{true})$ on both subtrees, and both subtrees satisfy \texttt{IsMinHeap}.
\item \emph{Local min-heap order} (\texttt{IsMinHeapLocal}): every node key~$a$ is $\le$ the root keys of its immediate non-empty children, recursively.
\item \emph{Leftist invariant} (\texttt{IsLeftist}): for every node $\mathrm{node}(rk, a, l, r)$, we have $rk = \mathrm{storedRank}(r) + 1$, $\mathrm{storedRank}(r) \le \mathrm{storedRank}(l)$, and both $l, r$ satisfy \texttt{IsLeftist}.
\item \emph{Combined validity}: $\mathrm{Valid}(h) := \mathrm{IsMinHeap}(h) \land \mathrm{IsLeftist}(h)$.
\end{enumerate}
\end{definition}

By transitivity of \texttt{TotalOrder.le}, \texttt{isMinHeap\_iff\_local} establishes $\mathrm{IsMinHeap}(h) \iff \mathrm{IsMinHeapLocal}(h)$ with zero axioms. Under \texttt{IsLeftist}, all three rank definitions coincide identically:

\begin{proposition}[Three-Way Rank Coincidence]
If $\mathrm{IsLeftist}(h)$, then
\[
\mathrm{storedRank}(h) = \mathrm{npl}(h) = \mathrm{trueNPL}(h)
\]
(\texttt{storedRank\_eq\_npl}, \texttt{storedRank\_eq\_trueNPL}, \texttt{npl\_eq\_trueNPL}).
\end{proposition}
Notice that \texttt{storedRank\_eq\_npl} depends on no axioms at all, while \texttt{storedRank\_eq\_trueNPL} uses $\mathrm{min}(\mathrm{trueNPL}(l), \mathrm{trueNPL}(r)) = \mathrm{trueNPL}(r)$ from the leftist bias $\mathrm{storedRank}(r) \le \mathrm{storedRank}(l)$.

\section{Exponential Size Lower Bound, Sharpness, and Logarithmic Rank}
\label{sec:bounds}

The core combinatorial bound holds for \emph{every} binary tree before assuming the leftist invariant:

\begin{theorem}[Universal Null-Path-Length Lower Bound, \texttt{pow2\_trueNPL\_le\_size\_succ}]
For every $h : \mathrm{LHeap}\,\alpha$,
\[
2^{\mathrm{trueNPL}(h)} \le \mathrm{size}(h) + 1.
\]
\end{theorem}
\begin{proof}
By structural induction on~$h$. For $h = \mathrm{empty}$, $2^0 = 1 \le 0 + 1$. For $h = \mathrm{node}(rk, a, l, r)$, let $m = \min(\mathrm{trueNPL}(l), \mathrm{trueNPL}(r))$. By monotonicity of $2^{(\cdot)}$ and the inductive hypotheses,
\[
2^{m+1} = 2^m + 2^m \le 2^{\mathrm{trueNPL}(l)} + 2^{\mathrm{trueNPL}(r)} \le (\mathrm{size}(l) + 1) + (\mathrm{size}(r) + 1) = \mathrm{size}(h) + 1. \qedhere
\]
\end{proof}

Combining this with the three-way rank coincidence and \texttt{le\_floorLog2\_of\_pow2\_le} yields the defining complexity guarantee of leftist heaps:

\begin{corollary}[Exponential Lower Bound and Logarithmic Right Spine]
If $\mathrm{IsLeftist}(h)$, then:
\begin{align*}
2^{\mathrm{storedRank}(h)} &\le \mathrm{size}(h) + 1 && (\text{\normalfont\texttt{pow2\_rank\_le\_size\_succ}}), \\
2^{\mathrm{npl}(h)} &\le \mathrm{size}(h) + 1 && (\text{\normalfont\texttt{pow2\_npl\_le\_size\_succ}}), \\
\mathrm{storedRank}(h) &\le \mathrm{floorLog2}(\mathrm{size}(h) + 1) && (\text{\normalfont\texttt{rank\_le\_floorLog2\_size\_succ}}), \\
\mathrm{npl}(h) &\le \mathrm{floorLog2}(\mathrm{size}(h) + 1) && (\text{\normalfont\texttt{npl\_le\_floorLog2\_size\_succ}}).
\end{align*}
\end{corollary}

To certify that the constant and additive $+1$ term in $2^{\mathrm{rank}(h)} \le \mathrm{size}(h) + 1$ cannot be improved, we define the uniform complete binary tree $\mathrm{completeTree}(a, 0) = \mathrm{empty}$ and $\mathrm{completeTree}(a, k+1) = \mathrm{node}(k+1, a, t, t)$ where $t = \mathrm{completeTree}(a, k)$.

\begin{theorem}[Sharpness, \texttt{pow2\_rank\_bound\_sharp}]
For every $a : \alpha$ and every $k \in \mathbb{N}$, the tree $t_k = \mathrm{completeTree}(a, k)$ satisfies $\mathrm{Valid}(t_k)$, $\mathrm{storedRank}(t_k) = k$, and
\[
2^{\mathrm{storedRank}(t_k)} = \mathrm{size}(t_k) + 1.
\]
\end{theorem}

\section{Verified Priority Queue Operations and Complexity}
\label{sec:ops}

\paragraph{Smart constructor.}
Given a key~$a$ and subtrees $l, r$, $\mathrm{makeNode}(a, l, r)$ places the child with larger \texttt{storedRank} on the left and stores $\min(\mathrm{storedRank}(l), \mathrm{storedRank}(r)) + 1$ as the new rank. We prove that \texttt{makeNode} preserves \texttt{size} (\texttt{makeNode\_size}), exact element multiplicity (\texttt{makeNode\_count}), universal predicates (\texttt{makeNode\_all}), \texttt{IsLeftist} (\texttt{makeNode\_isLeftist}), \texttt{IsMinHeap} when $a$ bounds both subtrees (\texttt{makeNode\_isMinHeap}), and exact rank (\texttt{makeNode\_storedRank}).

\paragraph{Merge and explicit step bound.}
The function $\mathrm{merge}(h_1, h_2)$ terminates on the decreasing measure $\mathrm{size}(h_1) + \mathrm{size}(h_2)$. When either input is \texttt{empty}, it returns the other; for two non-empty nodes, it selects the smaller root key, retains that node's left subtree, recursively merges its right subtree with the other heap, and reassembles with \texttt{makeNode}. We prove:
\begin{itemize}
\item \texttt{merge\_size}: $\mathrm{size}(\mathrm{merge}\,h_1\,h_2) = \mathrm{size}(h_1) + \mathrm{size}(h_2)$;
\item \texttt{merge\_count}: $\forall x,\; \mathrm{count}\,x\,(\mathrm{merge}\,h_1\,h_2) = \mathrm{count}\,x\,h_1 + \mathrm{count}\,x\,h_2$;
\item \texttt{merge\_mem\_iff}: $\mathrm{Mem}\,x\,(\mathrm{merge}\,h_1\,h_2) \iff \mathrm{Mem}\,x\,h_1 \lor \mathrm{Mem}\,x\,h_2$;
\item \texttt{merge\_valid}: $\mathrm{Valid}(h_1) \land \mathrm{Valid}(h_2) \implies \mathrm{Valid}(\mathrm{merge}\,h_1\,h_2)$;
\item \texttt{merge\_perm\_toList}: $\mathrm{List.Perm}\,(\mathrm{toList}\,(\mathrm{merge}\,h_1\,h_2))\,(\mathrm{toList}\,h_1 \mathbin{+\!\!+} \mathrm{toList}\,h_2)$.
\end{itemize}
To formalize worst-case running time directly inside Lean, we define the recursive call counter $\mathrm{mergeSteps}(h_1, h_2)$ mirroring the branching of \texttt{merge}, returning $1$ on base cases and $1 + \mathrm{mergeSteps}(\cdot)$ on recursive steps.

\begin{theorem}[Right-Spine and Logarithmic Merge Bounds]
For all heaps $h_1, h_2 : \mathrm{LHeap}\,\alpha$,
\[
\mathrm{mergeSteps}(h_1, h_2) \le \mathrm{npl}(h_1) + \mathrm{npl}(h_2) + 1
\qquad (\text{\normalfont\texttt{mergeSteps\_le\_npl}}).
\]
Consequently, whenever $\mathrm{IsLeftist}(h_1)$ and $\mathrm{IsLeftist}(h_2)$,
\begin{multline*}
\mathrm{mergeSteps}(h_1, h_2) \\
\le \mathrm{floorLog2}(\mathrm{size}(h_1) + 1) + \mathrm{floorLog2}(\mathrm{size}(h_2) + 1) + 1
\qquad (\text{\normalfont\texttt{mergeSteps\_le\_log\_bound}}).
\end{multline*}
\end{theorem}

\paragraph{Singleton, insert, findMin, and deleteMin.}
We define $\mathrm{singleton}(a) := \mathrm{node}(1, a, \mathrm{empty}, \mathrm{empty})$ and $\mathrm{insert}(a, h) := \mathrm{merge}(\mathrm{singleton}(a), h)$, proving \texttt{insert\_size}, \texttt{insert\_count}, \texttt{insert\_valid}, and the logarithmic bound (\texttt{insertSteps\_le\_log\_bound}):
\[
\mathrm{mergeSteps}(\mathrm{singleton}(a), h) \le \mathrm{floorLog2}(\mathrm{size}(h) + 1) + 2.
\]
The query $\mathrm{findMin}$ returns \texttt{none} iff $h = \mathrm{empty}$ (\texttt{findMin\_eq\_none\_iff}); when it returns $\mathrm{some}\,m$ on a valid min-heap, $m$ belongs to~$h$ (\texttt{findMin\_mem}), satisfies $\mathrm{le}(m, x) = \mathrm{true}$ for all $x$ in~$h$ (\texttt{findMin\_is\_min}), and is unique (\texttt{findMin\_unique}).

The operation $\mathrm{deleteMin}$ returns \texttt{none} on \texttt{empty} and $\mathrm{some}(a, \mathrm{merge}\,l\,r)$ on $\mathrm{node}(rk, a, l, r)$. We prove \texttt{deleteMin\_fst\_eq\_findMin}, \texttt{deleteMin\_size}, \texttt{deleteMin\_count}, \texttt{deleteMin\_valid}, minimality of the removed key relative to the remaining heap (\texttt{deleteMin\_min}), and the logarithmic bound (\texttt{deleteMinSteps\_le\_log\_bound}):
\[
\mathrm{mergeSteps}(l, r) \le 2 \cdot \mathrm{floorLog2}(\mathrm{size}(\mathrm{node}(rk, a, l, r))) + 1.
\]

\paragraph{Top-down and bottom-up heap construction.}
We implement both top-down insertion folding $\mathrm{fromList}(xs) := xs.\mathrm{foldr}\;\mathrm{insert}\;\mathrm{empty}$ and Okasaki's~\cite{okasaki1998} bottom-up pairwise construction $\mathrm{fromListFast}(xs) := \mathrm{mergeAll}(xs.\mathrm{map}\;\mathrm{singleton})$, where \texttt{mergePairs} merges adjacent pairs in a list of heaps and \texttt{mergeAll} iterates \texttt{mergePairs} (terminating via \texttt{mergePairs\_length\_lt}: for $|hs| \ge 2$, $|\mathrm{mergePairs}(hs)| < |hs|$). Both constructors are proved to preserve \texttt{Valid} (\texttt{fromList\_valid}, \texttt{fromListFast\_valid}), exact size equal to $|xs|$, and exact multiplicity equal to $\mathrm{listCount}\,x\,xs$.

\section{Verified Heapsort and Uniqueness Corollaries}
\label{sec:heapsort}

We define $\mathrm{drain}(h)$ by well-founded recursion on $\mathrm{size}(h)$, returning $[]$ on \texttt{empty} and $a :: \mathrm{drain}(\mathrm{merge}\,l\,r)$ on $\mathrm{node}(rk, a, l, r)$ (decreasing because $\mathrm{size}(\mathrm{merge}\,l\,r) = \mathrm{size}(l) + \mathrm{size}(r) < 1 + \mathrm{size}(l) + \mathrm{size}(r)$). We prove:
\begin{itemize}
\item \texttt{drain\_length}: $|\mathrm{drain}(h)| = \mathrm{size}(h)$,
\item \texttt{drain\_count}: $\forall x,\; \mathrm{listCount}\,x\,(\mathrm{drain}\,h) = \mathrm{count}\,x\,h$,
\item \texttt{drain\_mem\_iff}: $x \in \mathrm{drain}(h) \iff \mathrm{Mem}\,x\,h$,
\item \texttt{drain\_perm\_toList}: $\mathrm{List.Perm}\,(\mathrm{drain}\,h)\,(\mathrm{toList}\,h)$,
\item \texttt{drain\_isSorted}: $\mathrm{IsMinHeap}(h) \implies \mathrm{IsSorted}(\mathrm{drain}\,h)$.
\end{itemize}

Setting $\mathrm{heapsort}(xs) := \mathrm{drain}(\mathrm{fromList}\,xs)$ and $\mathrm{heapsortFast}(xs) := \mathrm{drain}(\mathrm{fromListFast}\,xs)$ yields the main sorting theorems:

\begin{theorem}[Correctness of Top-Down and Bottom-Up Heapsort]
For every list $xs : \mathrm{List}\,\alpha$ over a \texttt{TotalOrder}~$\alpha$:
\begin{align*}
&\mathrm{IsSorted}(\mathrm{heapsort}\,xs)
\;\land\;
\mathrm{SameElems}(\mathrm{heapsort}\,xs, xs)
\;\land\;
\mathrm{List.Perm}(\mathrm{heapsort}\,xs, xs)
\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad\qquad (\text{\normalfont\texttt{heapsort\_correct}}),
\\
&\mathrm{IsSorted}(\mathrm{heapsortFast}\,xs)
\;\land\;
\mathrm{SameElems}(\mathrm{heapsortFast}\,xs, xs)
\;\land\;
\mathrm{List.Perm}(\mathrm{heapsortFast}\,xs, xs)
\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad\qquad (\text{\normalfont\texttt{heapsortFast\_correct}}).
\end{align*}
\end{theorem}

Immediate corollaries of \texttt{eq\_of\_isSorted\_sameElems} establish exact canonicality:
\begin{itemize}
\item \texttt{heapsort\_eq\_heapsortFast}: $\mathrm{heapsort}\,xs = \mathrm{heapsortFast}\,xs$,
\item \texttt{heapsort\_of\_isSorted}: $\mathrm{IsSorted}(xs) \implies \mathrm{heapsort}\,xs = xs$,
\item \texttt{heapsort\_idempotent}: $\mathrm{heapsort}(\mathrm{heapsort}\,xs) = \mathrm{heapsort}\,xs$,
\item \texttt{heapsort\_perm\_invariant}: $\mathrm{SameElems}(xs, ys) \implies \mathrm{heapsort}\,xs = \mathrm{heapsort}\,ys$.
\end{itemize}

\section{Concrete Verified Examples and Invariant Independence}
\label{sec:examples}

All concrete examples are proved via equational rewriting with the verified unfolding lemmas (\texttt{merge\_empty\_left}, \texttt{merge\_empty\_right}, \texttt{merge\_node\_node}, \texttt{drain\_empty}, \texttt{drain\_node}) and kernel reduction, with no \texttt{native\_decide}:
\begin{itemize}
\item \emph{Sorting $\mathbb{N}$ with duplicates:} for $\mathrm{sampleNatList} = [3, 1, 4, 1, 5, 9, 2, 6, 5, 3]$, both \texttt{heapsort} and \texttt{heapsortFast} evaluate to $[1, 1, 2, 3, 3, 4, 5, 5, 6, 9]$ (\texttt{sampleNat\_heapsort}, \texttt{sampleNat\_heapsortFast}), and \texttt{sampleNat\_perm} witnesses \texttt{List.Perm}.
\item \emph{Sorting $\mathbb{Z}$ with negative keys:} for $\mathrm{sampleIntList} = [-5, 3, -1, 0, -5, 4, 2]$, \texttt{heapsort} evaluates to $[-5, -5, -1, 0, 2, 3, 4]$ (\texttt{sampleInt\_heapsort}).
\item \emph{Heap operations and bounds:} $\mathrm{exampleHeap} = \mathrm{fromList}\,[7, 2, 9, 1, 5, 3, 8, 4, 6]$ is valid (\texttt{exampleHeap\_valid}) with $\mathrm{size} = 9$ (\texttt{exampleHeap\_size}), $\mathrm{storedRank} = 3$ (\texttt{exampleHeap\_rank}), $2^3 \le 9 + 1$ (\texttt{exampleHeap\_rank\_bound}), and $\mathrm{findMin} = \mathrm{some}\,1$ (\texttt{exampleHeap\_findMin}); \texttt{deleteMin} returns $1$ and a heap of size~$8$ with $\mathrm{findMin} = \mathrm{some}\,2$ (\texttt{exampleHeap\_deleteMin\_min}). Merging with $\mathrm{completeTree}(0, 3)$ satisfies \texttt{mergeSteps\_le\_log\_bound} (\texttt{exampleHeap\_merge\_steps\_bound}).
\item \emph{Sharpness witness:} $\mathrm{completeTree}(0, 3)$ is valid with $\mathrm{storedRank} = 3$, $\mathrm{size} = 7$, and exact equality $2^3 = 7 + 1$ (\texttt{sharpWitness\_rank3}).
\item \emph{Invariant independence:} $\mathrm{nonLeftistMinHeap} = \mathrm{node}(2, 0, \mathrm{empty}, \mathrm{node}(1, 1, \mathrm{empty}, \mathrm{empty}))$ satisfies \texttt{IsMinHeap} (\texttt{nonLeftistMinHeap\_isMinHeap}) but violates \texttt{IsLeftist} (\texttt{nonLeftistMinHeap\_not\_isLeftist}), and satisfies $\mathrm{trueNPL} = 1 < 2 = \mathrm{npl}$ (\texttt{nonLeftistMinHeap\_npl\_gt\_trueNPL}), demonstrating that \texttt{IsLeftist} is genuinely independent of \texttt{IsMinHeap} and strictly necessary for the equality $\mathrm{npl} = \mathrm{trueNPL}$.
\end{itemize}

\section{Verification Summary and Axiom Audit}
\label{sec:audit}

The file \texttt{LeftistHeaps.lean} (1{,}607 lines, 56{,}400 bytes) compiles under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with zero imports, exit code~0, zero errors, and zero warnings. A textual scan confirms zero occurrences of \texttt{import}, \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe} in code (the single line mentioning those names is the file header comment). Table~\ref{tab:axioms} summarizes the exact \texttt{\#print axioms} output recorded in \texttt{anc/verification.log} (timestamp \texttt{2026-12-27T02:58:14Z}). Across all 28 audited declarations, 24 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 1 depends on \texttt{[propext, Quot.sound]}, 1 depends on \texttt{[propext]}, and 2 depend on no axioms at all.

\begin{table}[htbp]
\centering
\caption{Axiom audit of 28 key declarations from \texttt{anc/verification.log}. Abbreviations: \texttt{PE} = \texttt{propext}, \texttt{CC} = \texttt{Classical.choice}, \texttt{QS} = \texttt{Quot.sound}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration (under \texttt{LeftistHeaps.}) & Axioms \\
\midrule
\texttt{floorLog2\_pow2} & \texttt{PE, CC, QS} \\
\texttt{sameElems\_iff\_perm} & \texttt{PE, CC, QS} \\
\texttt{isSorted\_iff\_isPairwiseLe} & \texttt{PE} \\
\texttt{eq\_of\_isSorted\_sameElems} & \texttt{PE, CC, QS} \\
\texttt{LHeap.isMinHeap\_iff\_local} & (none) \\
\texttt{LHeap.storedRank\_eq\_npl} & (none) \\
\texttt{LHeap.storedRank\_eq\_trueNPL} & \texttt{PE, CC, QS} \\
\texttt{LHeap.npl\_eq\_trueNPL} & \texttt{PE, CC, QS} \\
\texttt{LHeap.pow2\_trueNPL\_le\_size\_succ} & \texttt{PE, CC, QS} \\
\texttt{LHeap.pow2\_rank\_le\_size\_succ} & \texttt{PE, CC, QS} \\
\texttt{LHeap.pow2\_npl\_le\_size\_succ} & \texttt{PE, CC, QS} \\
\texttt{LHeap.rank\_le\_floorLog2\_size\_succ} & \texttt{PE, CC, QS} \\
\texttt{LHeap.pow2\_rank\_bound\_sharp} & \texttt{PE, CC, QS} \\
\texttt{LHeap.merge\_size} & \texttt{PE, CC, QS} \\
\texttt{LHeap.merge\_count} & \texttt{PE, CC, QS} \\
\texttt{LHeap.merge\_valid} & \texttt{PE, CC, QS} \\
\texttt{LHeap.mergeSteps\_le\_log\_bound} & \texttt{PE, CC, QS} \\
\texttt{LHeap.insert\_valid} & \texttt{PE, CC, QS} \\
\texttt{LHeap.insertSteps\_le\_log\_bound} & \texttt{PE, CC, QS} \\
\texttt{LHeap.findMin\_is\_min} & \texttt{PE, QS} \\
\texttt{LHeap.deleteMin\_valid} & \texttt{PE, CC, QS} \\
\texttt{LHeap.deleteMinSteps\_le\_log\_bound} & \texttt{PE, CC, QS} \\
\texttt{LHeap.fromList\_valid} & \texttt{PE, CC, QS} \\
\texttt{LHeap.fromListFast\_valid} & \texttt{PE, CC, QS} \\
\texttt{LHeap.heapsort\_correct} & \texttt{PE, CC, QS} \\
\texttt{LHeap.heapsortFast\_correct} & \texttt{PE, CC, QS} \\
\texttt{LHeap.heapsort\_eq\_heapsortFast} & \texttt{PE, CC, QS} \\
\texttt{LHeap.heapsort\_idempotent} & \texttt{PE, CC, QS} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{LeftistHeaps.lean}) were generated by Google Gemini (Antigravity) and machine-checked by the Lean~4.37.1 kernel (Lean~FRO). No human author is claimed. The human contributor (Jaden Wong) sponsored the submission and reports no claimed understanding of the internal proofs beyond automated kernel verification results. All theorems, definitions, and concrete examples were mechanically checked by Lean~4.37.1 with zero errors, zero warnings, zero \texttt{sorry}s, and only standard axioms, as recorded in \texttt{anc/verification.log}.

\end{document}